\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,margin=22mm,footskip=10mm]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem*{mainthm}{Theorem}
\newcommand{\K}{\{4,5,11\}}
\newcommand{\pbd}{\operatorname{PBD}}
\title{Pairwise balanced designs at 25 orders\\with block sizes four, five and eleven}
\author{Christopher Nelson\\
\small Multitude Observatory - Multipass AI LLC\\
\small ORCID 0009-0008-1359-2574}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct index-one pairwise balanced designs with block sizes in $\{4,5,11\}$ at all 25 orders listed as possible exceptions for this set in the second edition of the Handbook of Combinatorial Designs. These include all 22 orders in the corresponding row of Greig's 2000 table. At order 58 three blocks of size eleven meet pairwise in three distinct points. A permutation of order nine generates the design from 27 base blocks. We give this construction in full and provide orbit representatives and a verifier for all 25 orders.
\end{abstract}

\section{The orders}
A $\pbd(v,K)$ of index one is a collection of subsets (blocks) of a
$v$-element set such that each block has size in $K$ and each unordered
pair of distinct points lies in exactly one block. Write $B(K)$ for
the set of orders admitting such a design.

\begin{mainthm}
The following orders belong to $B(\K)$.
\[
\begin{gathered}
38,\ 42,\ 43,\ 46,\ 50,\ 54,\ 58,\ 62,\ 66,\ 67,\ 70,\ 74,\ 78,\\
82,\ 90,\ 94,\ 98,\ 102,\ 106,\ 114,\ 118,\ 126,\ 130,\ 142,\ 154.
\end{gathered}
\]
\end{mainthm}

Greig \cite[Section 9.1, pp.~25--26]{G} lists the first 22 orders as
possible exceptions in the row for $\K$. Abel, Bennett and Greig
\cite[Table IV.3.23, pp.~249--251]{H} list these and the last three
in the same row on p.~250. We give explicit constructions for the
entire list. We do not know why the last three orders are absent
from Greig's table and make no claim of priority for individual orders.

Allowing additional block sizes preserves a design. Thus the theorem
also gives the entries $42,54$ for $\{4,5,7,11\}$ and all fifteen entries
\[
38,\ 42,\ 43,\ 46,\ 50,\ 54,\ 62,\ 66,\ 74,\ 78,\ 90,\ 98,\ 102,\ 114,\ 126
\]
for $\{4,5,9,11,19,31\}$ in Greig's first table on p.~26. We leave the
entry $30$ in the former row aside.

Taking the Handbook's distinction between genuine and possible
exceptions as given \cite[Table IV.3.23, pp.~250--251]{H}, the theorem
leaves no possible exception in either the $\K$ row or the
$\{4,5,9,11,19,31\}$ row. We do not reprove the nonexistence results
for the genuine exceptions.

\paragraph{Construction principle.}
If $b_i$ counts the blocks of size $i$, then
$6b_4+10b_5+55b_{11}=\binom v2$. Each order in the theorem is $2$ or $3$
modulo four, so $b_{11}$ is odd. We often start with one invariant
eleven. At nine orders we use several, which lets the generating group
move one large block to another. We then cover the remaining pairs by
orbits of smaller blocks. The next section gives a full example. Section~4
proves the theorem by finite verification.

\newpage
\section{A triangle of elevens at order 58}
Write $9i+x$ for point $x$ of layer $i$, where $0\le i<6$ and
$x\in\mathbb Z/9\mathbb Z$ is represented by $0,\ldots,8$. Adjoin
$p_j=54+j$ for $j\in\mathbb Z/3\mathbb Z$ and $q=57$. The generator
$g$ adds one within each layer, sends $p_j$ to $p_{j+1}$ and fixes $q$.
For $j=0,1,2$, take the block
\[
 L_j=\{p_{j+1},p_{j+2}\}\ \cup\
 \{9i+x:0\le i<3,\ x\equiv j\pmod 3\}.
\]
Then $gL_j=L_{j+1}$ and $L_j\cap L_{j+1}=\{p_{j+2}\}$.
The three intersections are distinct.

\begin{center}
\small
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
\toprule
 & Base block & & Base block & & Base block\\
\midrule
$1$ & $55,56,0,3,6,9,12,15,18,21,24$ & $10$ & $3,7,32,45,53$ & $19$ & $9,20,25,39$ \\
$2$ & $54,57,27,30,33$ & $11$ & $5,6,19,45,49$ & $20$ & $9,27,42,50$ \\
$3$ & $57,36,39,42$ & $12$ & $0,14,27,35$ & $21$ & $18,20,44,51$ \\
$4$ & $57,45,48,51$ & $13$ & $0,19,33,37$ & $22$ & $9,22,28,47$ \\
$5$ & $57,0,10,20$ & $14$ & $0,2,13,42$ & $23$ & $9,11,35,53$ \\
$6$ & $54,3,39,34,41$ & $15$ & $0,26,28,30$ & $24$ & $9,13,41,52$ \\
$7$ & $54,12,35,43,52$ & $16$ & $0,25,32,41$ & $25$ & $9,23,43,46$ \\
$8$ & $54,18,45,47$ & $17$ & $0,39,44,45$ & $26$ & $18,19,28,40$ \\
$9$ & $12,20,28,32,48$ & $18$ & $0,16,17,43$ & $27$ & $27,37,38,51$ \\
\bottomrule
\end{tabular}
\end{center}
\noindent
Take all distinct translates of each base block above. Block 1 is $L_0$.
Blocks 1--4 have three translates each and the others have nine.
This gives 168 fours, 48 fives and three elevens.

\paragraph{How the search was reduced.}
Blocks 1--8 account for every pair involving a $p_j$ or $q$.
For example, after $L_1,L_2$ and block 2, the neighbours still needed
at $p_0$ form eleven triples under $g^3$. Blocks 6--8 use four, four
and three of these triples respectively, counting their $g^3$-translates.
At a point on $e$ elevens, the numbers $r_4,r_5$ of incident smaller
blocks satisfy $3r_4+4r_5=57-10e$. We chose blocks 9--11 so that
$r_5\equiv-e\pmod 3$ at every point before adding the last fours.

For a pair in different layers $i<j$, its orbit is specified by
$(i,j,y-x\bmod 9)$, with $x$ in layer $i$ and $y$ in layer $j$.
Within one layer use the smaller circular distance, from 1 to 4.
Hence there are $15\cdot9+6\cdot4=159$ pair orbits among the 54
layer points. Each has length nine. Blocks 1--4 and their translates
use 15 of these orbits. Block 5 uses three, blocks 6--8 use fifteen,
and blocks 9--11 use thirty. This leaves 96. Base blocks 12--27
each use six different orbits, with no overlap, as can be checked
using the differences above. This is an exact cover on 96 objects.
The verifier below also checks all $\binom{58}2=1653$ pairs directly.

\section{Reading the certificates}
For each $v$ use the entry keyed by its decimal representation in
\texttt{anc/seeds.json}. The points are $0,\ldots,v-1$. Each array
$g$ in \texttt{gens} gives the permutation $x\mapsto g[x]$, indexed
from zero. Form the group $G$ by starting with the identity and
repeatedly multiplying on the left by every generator until no new
permutation appears. This gives the group since permutations of a
finite set have finite order. For each $B$ in \texttt{base} include
the distinct images $\{g(x):x\in B\}$ for $g\in G$.
Append each block of \texttt{extra} once, without developing it.
Only $90$ and $142$ use this last step. The group $G$ need not preserve
the extras. At $90$ the generator sends $\{70,71,72,73\}$ to
$\{71,72,73,74\}$, which is absent from the design. We do not
determine full automorphism groups.

\paragraph{An example with one large block.}
At $v=66$ the generator cycles $0,\ldots,54$ and $55,\ldots,65$
in parallel. Take the second cycle as a block and develop
\[
\{0,1,3,47\},\quad\{0,4,23,64\},\quad\{0,5,20,34,56\},\quad
\{0,6,30,48,65\},\quad\{0,10,22,38\}.
\]
Within the first cycle the shorter distances in these five blocks run
through $1,\ldots,27$ once. For mixed pairs $(x,55+y)$ the residues
$y-x$ modulo eleven are $(9,5,8)$, $(1,7,3,0)$ and $(10,4,2,6)$.
Each residue gives one orbit of 55 pairs, so these blocks suffice.

\newpage
\section{Verification}
\begin{proof}[Proof of the theorem]
Apply the construction of Section~3 at each order. The table records
the number of base and extra blocks, the counts after expansion and
the number of unordered pairs checked.

\begin{center}
\small
\setlength{\tabcolsep}{8pt}
\renewcommand{\arraystretch}{0.94}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$v$ & $|G|$ & Bases & Extras & $b_4$ & $b_5$ & $b_{11}$ & Pairs\\
\midrule
38 & 9 & 11 & 0 & 63 & 27 & 1 & 703 \\
42 & 6 & 24 & 0 & 91 & 26 & 1 & 861 \\
43 & 6 & 28 & 0 & 103 & 23 & 1 & 903 \\
46 & 5 & 29 & 0 & 95 & 41 & 1 & 1035 \\
50 & 9 & 20 & 0 & 90 & 63 & 1 & 1225 \\\addlinespace[2pt]
54 & 6 & 37 & 0 & 126 & 62 & 1 & 1431 \\
58 & 9 & 27 & 0 & 168 & 48 & 3 & 1653 \\
62 & 12 & 24 & 0 & 131 & 105 & 1 & 1891 \\
66 & 55 & 6 & 0 & 165 & 110 & 1 & 2145 \\
67 & 28 & 11 & 0 & 126 & 140 & 1 & 2211 \\\addlinespace[2pt]
70 & 42 & 14 & 0 & 175 & 98 & 7 & 2415 \\
74 & 63 & 8 & 0 & 336 & 63 & 1 & 2701 \\
78 & 33 & 15 & 0 & 308 & 110 & 1 & 3003 \\
82 & 21 & 27 & 0 & 301 & 113 & 7 & 3321 \\
90 & 35 & 14 & 21 & 285 & 191 & 7 & 4005 \\\addlinespace[2pt]
94 & 45 & 15 & 0 & 346 & 180 & 9 & 4371 \\
98 & 29 & 26 & 0 & 638 & 87 & 1 & 4753 \\
102 & 39 & 21 & 0 & 416 & 260 & 1 & 5151 \\
106 & 30 & 28 & 0 & 340 & 347 & 1 & 5565 \\
114 & 57 & 17 & 0 & 361 & 323 & 19 & 6441 \\\addlinespace[2pt]
118 & 52 & 26 & 0 & 598 & 260 & 13 & 6903 \\
126 & 55 & 21 & 0 & 440 & 518 & 1 & 7875 \\
130 & 52 & 33 & 0 & 845 & 260 & 13 & 8385 \\
142 & 55 & 24 & 72 & 991 & 346 & 11 & 10011 \\
154 & 143 & 12 & 0 & 1001 & 572 & 1 & 11781 \\
\bottomrule
\end{tabular}
\end{center}

Run \texttt{python -I -S check.py} in \texttt{anc/} with Python 3.9 or later.
The program validates the orders, permutations, labels and block sizes
and checks that the base orbits are disjoint. Starting with all unordered
pairs, it deletes every pair in each block, failing on any attempted
second deletion. It requires the final set to be empty. Thus every pair
occurs exactly once. The output ends with
\texttt{PASS 25 designs, 100739 pairs}.
\end{proof}

\paragraph{How the work was made.}
Christopher Nelson set up Multitude and authorised it to deposit papers that pass its checks. Christopher Nelson has not checked the mathematics. Anthropic Claude Fable 5.2 found 13 designs. OpenAI GPT-6.3 Astra found the other 12, including order 58, assembled the certificates and wrote the manuscript. Both models wrote verification programs. These are computational checks by AI systems.

\end{document}